\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,xcolor,fancyhdr}
\usepackage[includeheadfoot,top=19mm,bottom=18mm,left=26mm,right=26mm,headheight=16pt,headsep=16pt,footskip=27pt]{geometry}
\definecolor{ink}{HTML}{163751}
\definecolor{accent}{HTML}{086B69}
\definecolor{quiet}{HTML}{506577}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
 pdfauthor={Xiangpeng Zhu},pdftitle={Large Orbits and Fractional Triangle Decompositions of Balanced Tripartite Graphs}]{hyperref}
\fancypagestyle{firstpage}{\fancyhead{}}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-2.1ex plus -.6ex}{1.05ex}{\color{ink}\sffamily\Large\bfseries}}
\makeatother
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\lead}[1]{\par\noindent{\sffamily\bfseries\color{accent}#1}\enspace}
\newcommand{\E}{\mathbb E}

\newcommand{\half}{\tfrac12}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[1]
\newcommand{\pos}[1]{[#1]_+}
\newcommand{\file}[1]{\texttt{\detokenize{#1}}}
\newcommand{\res}[2]{\par\medskip\noindent{\color{ink}\bfseries Theorem #1.} \emph{#2}\par\smallskip}
\newcommand{\subhead}[1]{\par\medskip\noindent{\sffamily\bfseries\color{accent}#1}\par\nobreak}
\begin{document}
\thispagestyle{firstpage}
\vspace*{-19pt}
{\noindent\color{accent}\sffamily\small\bfseries EXTREMAL GRAPH THEORY\enspace /\enspace V7\enspace / \enspace REVIEW DRAFT\par}
\vspace{8pt}
{\noindent\raggedright\color{ink}\sffamily\bfseries\fontsize{22}{25}\selectfont
Large Orbits and Fractional\\
Triangle Decompositions of\\
Balanced Tripartite Graphs\par}
\vspace{7pt}
{\noindent\large Xiangpeng Zhu\par}
\vspace{7pt}
{\color{accent}\hrule height 0.9pt}
\vspace{9pt}

\noindent\textbf{Abstract.}
Let $G$ be a balanced tripartite graph with $n$ vertices in each part. Assume that every vertex has equal degrees into the other two parts, each at least $3n/4$. We give a computer-assisted proof of a fractional triangle decomposition when one part-preserving group has an orbit of size at least $2n/3$ in each part. If the three complements of the chosen orbits are pairwise completely joined, a direct construction lowers the required size to $3n/5$, allowing unequal orbit sizes and nonconstant degrees. For certificates assigning zero mass to triples of small orbits we obtain the sharp threshold $1-p_*\approx0.6983041264$, where $1-5p_*+8p_*^2-8p_*^3=0$. We also determine exact parameter intervals for specific constructions. The unrestricted partite degree problem remains open in this work.

\section{Introduction}
A fractional triangle decomposition assigns nonnegative weights to triangles so that the weights on each edge sum to one. Summing over the edges from a vertex into either opposite part counts the same triangle weight. Thus the two degrees must agree. We call this condition \emph{triangle-divisibility} and denote the common degree at $v$ by $d(v)$.

Let $G$ be a finite simple graph with independent parts $V_1,V_2,V_3$ of size $n$. Throughout, assume triangle-divisibility and $d(v)\ge3n/4$. Fix $\Gamma\le\operatorname{Aut}(G)$ preserving each part setwise. In $V_i$ distinguish one orbit $C_i$ and call every other orbit small. Write
\[
 A_i=V_i\setminus C_i,\quad q_i=|C_i|/n,\quad p_i=1-q_i,\quad
 q=\min_i q_i,\quad p=1-q.
\]
The group and the distinguished orbits are part of the input.

\lead{Main results.} Theorem A in Section~\ref{two} gives a certificate for $q\ge2/3$. Theorem B in Section~\ref{completeB} treats $q\ge3/5$ when all three pairs of remainders are complete.

\lead{The general threshold.} Write $\widehat\delta_f$ for the infimum of $c$ such that every sufficiently large triangle-divisible balanced tripartite graph with $\min_v d(v)\ge cn$ admits a fractional triangle decomposition. Barber et al.~\cite[Corollary 1.6]{barber} show that, for every fixed $\varepsilon>0$ and sufficiently large $n$, partite minimum degree $(\widehat\delta_f+\varepsilon)n$ suffices for an integral decomposition. Thus $\widehat\delta_f=3/4$ would imply the asymptotic Daykin--H\"aggkvist conjecture on partial Latin squares.

Bowditch and Dukes~\cite[Theorem 1.3]{bd} proved $\widehat\delta_f<0.96$. Yu and Feng~\cite[Theorem 1.3]{yf} gave the sufficient degree $(23/25-\eta)n$ for some $\eta>0$. He and Cheng~\cite[Theorem 1.1]{hc} proved sufficiency of $4n/5$ for every $n$. Independently, Allsop et al.~\cite[Theorem 1.3]{ab} proved sufficiency of $(0.769-\eta')n$ for some $\eta'>0$ and every $n$.

\newpage
\lead{Why $3/4$?} The fractional obstruction adapts a construction of Wanless for noncompletable partial Latin squares~\cite{wan}. For $4\mid n$ and $n\ge8$, Allsop et al.~\cite[Proposition 1.5]{ab} add one entry to an $n/4$-plex. Each row, column and symbol initially occurs $n/4$ times. The extra entry raises the maximum occurrence count to $n/4+1$, so the complementary graph has partite minimum degree $3n/4-1$. Their proof excludes even a fractional decomposition. Taking arbitrarily large multiples of four gives
\[
               3/4\le\widehat\delta_f<0.769.
\]
Our results impose orbit hypotheses at degree $3n/4$ and leave this general interval unchanged. Delcourt, Lesgourgues and Postle~\cite{dlp} study a related fractional problem for two-dimensional simplicial complexes.

\lead{Relation to the two-orbit theorem.} The earlier theorem~\cite[Theorem 1]{orbit} assumes a common degree and at most two orbits per part. It covers two equal orbits per part, where $q=1/2$ for that action. Here the number of small orbits is unrestricted, and Theorems A, B, Z and X allow varying degrees. To our knowledge, no earlier work determines the sharp zero-mass threshold for the certificate of Section~\ref{criterion}. We make no claim of priority.

\subhead{Results and organization}
Regularity means that $d(v)=\rho n$ for all $v$. A profile lists the orbit labels and their proportions. The table gives the additional hypotheses.

\begin{center}
\small\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}llp{.67\linewidth}@{}}
\toprule
Result & Sufficient $q$ & Additional hypotheses\\
\midrule
A & $2/3$ & No further hypotheses.\\
B & $3/5$ & Every cross-pair of remainders is complete.\\
Z & $1-p_*$ & None. The threshold is sharp for zero mass on small triples.\\
X & $2/3$ & Every small orbit has density at least $3/4$ to both opposite distinguished orbits.\\
P & $2/3$ & Regularity and lower bounds on normalized pair densities and their sums.\\
P$'$ & $2/3$ & Regularity, a bound on exceptions along each line, and a mass constraint.\\
M & $2/3$ & Degree $3n/4$ and matched profiles with disjoint empty diagonal blocks among the small orbits.\\
M$_\theta$ & $2/3$ & The same pattern with common diagonal density $\theta\in[0,1]$.\\
U & $2/3$ & Unequal profiles allowed in that pattern, with each special orbit at most half the small mass of its part.\\
\bottomrule
\end{tabular}
\end{center}

Z and X use zero mass on small triples. The eight-cell obstruction at $2/3$ motivates the positive mass in P and P$'$. A second obstruction leads M, M$_\theta$ and U to use the positive part of a minimum in place of the positive part of a sum.

Let $\theta_{\rm zero}$ be the infimum of $s$ such that every input with $q\ge s$ has a certificate with zero mass on all small triples. Define $\theta_{\rm cert}$ by allowing arbitrary nonnegative mass, and $\theta^*$ by requiring only a fractional decomposition. Thus
\[
  \theta^*\le\theta_{\rm cert}\le\theta_{\rm zero}.
\]
We obtain $\theta_{\rm cert}\le2/3<\theta_{\rm zero}=1-p_*$. A failed certificate on one fixed partition gives no lower bound on $\theta^*$.

\newpage
\section{A certificate on triples of orbits}\label{criterion}
We recall the criterion of \cite[Theorem 2]{orbit} and include its proof for completeness. Fix a part-preserving group \(\Gamma\), with any number of orbits. Independently in each \(V_i\), choose a vertex orbit \(O_i\) with probability \(|O_i|/n\). Write \(\E_i\) for averaging over that coordinate alone and \(\E\) for the product average. A triple of chosen orbits is a \emph{cell}. Throughout, \(\{i,j,k\}=\{1,2,3\}\). Put
\[
           r_i=\frac{e(O_j,O_k)}{|O_j|\,|O_k|}.
\]
The subscript denotes the omitted part. The value of \(r_i\) is independent of \(O_i\). Every vertex in \(O_j\) has \(r_i|O_k|\) neighbours in \(O_k\), by transitivity on \(O_j\).

\begin{theorem}[Weighted orbit certificate]\label{thm:cert}
Suppose nonnegative real functions \(\lambda,L_1,L_2,L_3\) on the cells satisfy, pointwise for every \(i\),
\begin{align}
 \E_i\lambda=r_i,\qquad &\E_i L_i\le1, \label{eq:budget}\\
 L_i&\le L_j+L_k,\label{eq:triangle}\\
 \lambda&\le\sum_{\ell=1}^3 L_\ell(r_\ell-\half).\label{eq:cap}
\end{align}
Then \(G\) admits a fractional triangle decomposition.
\end{theorem}

\begin{proof}
Let \(M\) be the edge-by-triangle incidence matrix. By Farkas' lemma, \(Mf=\mathbf1,\ f\ge0\) is feasible if every real edge weighting \(y\) with \(M^\top y\ge0\) has nonnegative total weight. Average \(y\) over \(\Gamma\). This preserves both the triangle inequalities on \(y\) and its total, so we may assume invariance.

On the edges between \(O_j,O_k\), let \(b_i\) be the minimum weight and \(A_i\) the mean weight minus \(b_i\). Set both to zero for an empty pair. At any fixed vertex of \(O_j\), the sum of \(y(e)-b_i\) over its edges to \(O_k\) is \(|O_k|r_iA_i\). Indeed this sum is constant on \(O_j\) by invariance, and summing over \(O_j\) gives \(e(O_j,O_k)A_i\).

Consider a cell with all pairs nonempty and put \(h=\max(0,-\sum_i b_i)\). For each \(i\), choose an edge of weight \(b_i\) between \(O_j,O_k\). Its endpoints have at least \(|O_i|(r_j+r_k-1)\) common neighbours in \(O_i\). For each such neighbour, the sum of the two incident excesses over the respective minima is at least \(h\), by the triangle constraint and nonnegativity of the excesses. Enlarging the two sums to all neighbours in \(O_i\) and dividing by \(|O_i|\) gives
\[
                    r_j A_j+r_k A_k\ge (r_j+r_k-1)h .
\]
Multiply by \(\alpha_i=(L_j+L_k-L_i)/2\ge0\) and sum over \(i\). Since \(\alpha_j+\alpha_k=L_i\), the result is \(\sum_i L_i r_i A_i\ge h\sum_i L_i(r_i-\half)\ge h\lambda\).
Consequently \(\sum_i L_i r_i A_i+\lambda\sum_i b_i\ge0\). This last inequality also holds in an empty-pair cell, where \eqref{eq:budget} and nonnegativity force \(\lambda=0\).

Average over all cells. Since \(r_i,A_i,b_i\) do not depend on \(O_i\) and \(r_i A_i\ge0\), \eqref{eq:budget} yields
\[
0\le\sum_i\E[L_i r_i A_i+\lambda b_i]
 \le\sum_i\E[r_i(A_i+b_i)]=\frac{1}{n^2}\sum_{e\in E(G)}y(e).\qedhere
\]
\end{proof}

\subhead{Conventions}
We call the right side of \eqref{eq:cap} the capacity and $\E_i L_i\le1$ the budget for the opposite pair. The coefficient of a pair $UV$ is also denoted by $L_{UV}$. A letter $A$ in a cell type stands for one small orbit, not their union. Integrals use the original masses $|O|/n$ unless explicitly conditioned. Write $s_+=\max(s,0)$.

\subsection{Completing the marginals}
The three part-pair densities agree, since the two counts at each vertex agree. Denote their common value by $\rho$. Put
\[
 D_i=\int_{A_i}d(v)/n,\qquad m_{ij}=e(A_i,A_j)/n^2.
\]
We start by specifying the $AAA$ masses. Fill cells in order of increasing number of distinguished coordinates. Whenever coordinate $i$ is distinguished, set
\begin{equation}\label{rec}
 \lambda=(r_i-\int_{A_i}\lambda)/q_i,\qquad
 L_i=(1-\int_{A_i}L_i)/q_i .
\end{equation}
Only the coefficient indexed by $i$ is determined by that budget. For the mass, all applicable directions give the same answer. Indeed, fix a small orbit $S\subset A_i$. Write $u,v$ for the numbers of neighbours of a vertex in $S$ in $A_j,A_k$, respectively, divided by $n$. Expanding either recursion gives
\begin{align}
q_jq_k\lambda(S,C_j,C_k)&=d(S)/n-u-v+\int_{A_j\times A_k}\lambda(S,\cdot,\cdot),\label{acc}\\
q_1q_2q_3\lambda(C_1,C_2,C_3)&=\rho-\sum_iD_i+\sum_{i<j}m_{ij}-\int_{AAA}\lambda.\label{ccc}
\end{align}
In \eqref{acc} the first marginal contributes $d(S)/n-u$ or $d(S)/n-v$. Removing the opposite small coordinate subtracts the other neighbour proportion and adds back the intersection. Integrating \eqref{acc} over $S$ gives the subtracted term in \eqref{ccc}, since $q_jq_k r(C_j,C_k)=\rho-D_j-D_k+m_{jk}$.

When all budgets are tight, the expected capacity minus the expected mass is
\begin{equation}\label{total}
  \sum_i\E(r_i-\half)-\rho=2(\rho-3/4).
\end{equation}
In particular, at $\rho=3/4$ equality in capacity off $CCC$ forces equality there too. If the coefficients at $CCC$ are nonnegative and each distinguished pair has density above $1/2$, the last mass is then nonnegative.

\lead{Realization of examples.} Rational data with consistent row and column degrees can be realized with the stated orbits. Take a common denominator $m$ of the densities. Choose $n$ so each prescribed orbit splits into $m$ equal classes labelled modulo $m$. Orient the three part pairs cyclically. At density $r$, join classes completely when the directed label difference belongs to $\{0,\ldots,mr-1\}$. Simultaneous translation and permutations within classes give a group with precisely the prescribed orbits.

\section{A sharp threshold for zero mass}\label{zero}
\res{Z}{Let $p_*$ be the root of $F_0(p)=1-5p+8p^2-8p^3$ in $(3/10,151/500)$. Then $\theta_{\rm zero}=1-p_*$.}
\res{X}{If $q\ge2/3$ and every small orbit has density at least $3/4$ to each opposite distinguished orbit, a zero-mass certificate exists.}

We give a common construction and then separate the two estimates that need different hypotheses. In both cases $p_i\le1/3$. Write
$\varepsilon=\rho-3/4$ and $\eta_i=D_i-3p_i/4$, so $0\le\eta_i\le\varepsilon$.

\subsection{The construction}
Set $\lambda=L_i=0$ on $AAA$. On $AAC$ with distinguished coordinate $k$, take
\[
 \lambda=r_k/q_k,\quad L_k=1/q_k,\quad
 L_i=L_j=\frac{1}{2q_k(r_i+r_j-1)}.
\]
The minimum degree gives $q_k(r_i+r_j-1)\ge1/2-p_k>0$. Since $r_i+r_j\le2$, the triangle inequalities hold. The capacity equals the mass. On $ACC$ the numerator in \eqref{acc} is at least $3/4-2/3$. Also
\[
 2D_i\le p_i(q_j+q_k)+m_{ij}+m_{ik},\qquad
 \sum_i D_i-\sum_{i<j}m_{ij}\le\sum_i p_i-\sum_{i<j}p_ip_j\le 2/3 ,
\]
where the last expression is increasing in each $p_i$ on this box. Thus \eqref{ccc} is positive.

For $S,C_j,C_k$ put $x=p_j$, $y=p_k$, $A=1-x$, $B=1-y$ and $d(S)/n=3/4+e$. Define
\[
\begin{aligned}
 h&=A(1-r(S,C_j)),&g&=B(1-r(S,C_k)),\\
 t&=1-r(C_j,C_k),& R&=1/2-t,\qquad D=At,\quad D'=Bt .
\end{aligned}
\]
Here $D$ has no part index. We have $0\le h,g\le1/4-e$, $D,D'\le1/4$, and $R\ge1/8$. For $O_k\subset A_k$ and $O_j\subset A_j$, put
$z_k=A(1-r(O_k,C_j))$ and $z_j=B(1-r(O_j,C_k))$. Both lie in $[0,1/4]$. The budgets used so far for $SC_j$ and $SC_k$ are
\[
 E=\int_{A_k}\frac1{2(A-h-z_k)},\qquad
 F=\int_{A_j}\frac1{2(B-g-z_j)}.
\]
Thus $E\le y/(1-2x)$ and $F\le x/(1-2y)$, both at most one. Let
\[
a=A(1-E),\quad b=B(1-F),\quad c=A/2-h,\quad f=B/2-g,
\qquad
\]
\[
N=1/4-(x+y)/2-e+cE+fF.
\]
By \eqref{acc}, $N=AB\lambda-c(1-E)-f(1-F)$. Set
\[
  AB(L_k,L_j,L_i)=\big(a,b,\max\{N/R,|a-b|\}\big).
\]
This exhausts the two small-to-distinguished budgets. It ensures capacity and the two lower triangle inequalities. The remaining tasks are to show
\begin{equation}\label{three}
 N\le R(a+b),\qquad L_i\le 3/2,\qquad
 \sigma=\pos{R|a-b|-N}\le 2e/3+\varepsilon-\eta_k
\end{equation}
with the last inequality oriented by interchanging $j,k$ so $b\ge a$. Here $\sigma$ is the excess capacity multiplied by $AB$.

\subsection{The upper triangle inequality}
The degree bound on $C_j$ gives $\int_{A_k}z_k\le A/4-BD$ by counting missing edges. Put $d=1/4-D$. Then
\[
 D+(A-h-D)E=1/4+y/2-d(1-E)
 -\int_{A_k}\frac{1/4-z_k}{2(A-h-z_k)} .
\]
The integral is at least $(x/4-Bd)_+/(2A)$ by the preceding bound. In Z the two deductions together are at least
\[
 d\left(1-\frac{y}{1-2x}\right)+\frac{(x/4-Bd)_+}{2A}
 \ \ge\ x\min\left\{\frac1{8A},\frac{1-y/(1-2x)}{4B}\right\}.
\]
This follows by evaluating the piecewise linear function at $0,x/(4B)$. The second entry of the minimum is nonincreasing in both variables. Hence we can deduct at least $\kappa x$, where
\[
 \kappa=\frac{1-3p_*}{4(1-p_*)(1-2p_*)}<1/8 .
\]
The cubic has opposite signs at the stated endpoints and derivative $-24(p-1/3)^2-7/3<0$. Clearing denominators gives
\[
 4(1-p_*)(1-2p_*)\big(1/2+p_*-2p_*\kappa-3/4\big)=-F_0(p_*)=0.
\]
Adding the bound with $j,k$ interchanged therefore gives
\begin{equation}\label{upperZ}
 D+(A-h-D)E+D'+(B-g-D')F\le 1/2+(1/2-\kappa)(x+y)\le3/4 .
\end{equation}
In X we instead have $h,z_k\le A/4$ and $g,z_j\le B/4$. Hence $E\le y/A\le1/2$ and $F\le x/B\le1/2$. The deductions are at least $d/2+(x/4-Bd)_+/2\ge x/8$. The bound in \eqref{upperZ} becomes $1/2+3(x+y)/8\le3/4$. Subtracting $3/4+e$ from the left side gives $N-R(a+b)$, as required.

\subsection{Bounding the last coefficient}
For fixed $z_k$ the fraction on the left below decreases with $h$. At $h=0$ use the chord of the convex function of $z_k$ on $[0,1/4]$. This gives
\[
 \frac{c}{2(A-h-z_k)}\le\frac{A-1/4+z_k}{4A-1},\quad
 cE\le\frac{Ay-x/4+B(1/4-D)}{4A-1}.
\]
The other bound is $fF\le[Bx-y/4+A(1/4-D')]/(4B-1)$. Suppose $x\ge y$. Let $P=ABR$, $P_0=A(1-2y)/4$, $\Delta=P-P_0$. Counting edges from $C_j$ gives $ABr(C_j,C_k)\ge A(3/4-y)$, so $\Delta\ge0$. Substitute $B(1/4-D)=\Delta+(x-y)/4$ and $A(1/4-D')=\Delta$. Dropping $-e$ and the nonpositive term $(y-x)((4A-1)^{-1}-(4B-1)^{-1})/4$ yields
\[
 N\le\frac{1-x-y}4+\frac{x-y}{4(4A-1)}
 +\Delta\left(\frac1{4A-1}+\frac1{4B-1}\right)\le P/A .
\]
Indeed $4A-1\ge1$ and $2/(4A-1)\le1/A$. Also $|a-b|\le B$. Swapping the two parts when $x<y$ gives $L_i\le1/\min(A,B)\le3/2$ in either case.

\subsection{Controlling excess capacity}
Order the parts so $b\ge a$. We seek $s\ge t$ such that $AB(s-t)\le\varepsilon-\eta_k$ and $b-a\le AB$. With $R'=1/2-s$ it suffices to show
\begin{align}
 W&=N-R'(b-a)+2e/3\notag\\
  &=1/4-(x+y)/2-e/3-R'(x-y)+(As-h)E+(B-g-Bs)F\ge0 .
 \label{slack}
\end{align}
Indeed, replacing $R'$ by $R$ costs at most $(s-t)AB$.

\lead{Case X.}
Here $b-a=x-y+AE-BF\le x\le AB$. Choose $s=\max(t,1/4)\le3/8$. If $t<1/4$, the excess edge mass from $C_k$ to $C_j$ over density $3/4$ is $AB(1/4-t)$. The excess from $C_k$ to $A_j$ is nonnegative, and their sum is $\varepsilon-\eta_k$. This proves the desired bound on $s-t$.

Since $As-h\ge0$ and $B-g-Bs\ge3B/8$, use $E\ge y/[2(A-h)]$ and $F\ge x/[2(B-g)]$ in \eqref{slack}. We obtain
\[
 W\ge\frac14-\frac e3-\frac{1-s}{2}\left(x+\frac{yh}{A-h}\right)
 -\frac s2\left(y+\frac{xg}{B-g}\right).
\]
For $e\le1/12$, $h/(A-h)\le1/3\le1/2-2e$. Otherwise $A-h\ge2/3-1/4+e\ge1/2$ and $h\le1/4-e$, giving the same bound. The identical estimates hold for $g/(B-g)$ since $g\le\min(B/4,1/4-e)$. Each parenthesis is at most $(3/2-2e)/3$, proving $W\ge0$.

\lead{Case Z.}
Now $F\ge x/(2B)$ implies
\[
 b-a\le x/2+xy/(1-2x)\le AB ,
\]
where it suffices to check $x=y=151/500$. Set $z=x^{-1}\int_{A_j} z_j$ for $x>0$ and $z=0$ otherwise. Since $xz=xB-D_j+m_{jk}$,
\[
 s=\frac{B/4-xz}{AB}=t+\frac{\varepsilon-\eta_k}{AB}
 \le\frac{1}{4A}<\half .
\]
The positive coefficient of $F$ permits Jensen's bound $F\ge x/[2(B-g-z)]$. Its contribution is then at least $x/2+x(z-Bs)/[2(B-g-z)]$. Put $k_0=1/4-As=xz/B$. When $As-h\ge0$ use $E\ge y/[2(A-h)]$, otherwise use $E\le y/[2(A-h-1/4)]$. Both resulting bounds for $(As-h)E$ decrease with $h$ and agree at the sign change. Thus we may set $h=1/4-e$. Minimize the other fraction by choosing $g$ at an endpoint of $[0,1/4-e]$. It suffices to prove
\[
 G(e)=\frac14-\frac x2-\frac e3+s(x-y)
 +\frac{y(e-k_0)}{2(A-b_0+e)}
 +\frac{x(z-Bs)}{2(B-a_0-z)}\ge0,
\]
where $b_0=1/2$ for $e\le k_0$ and $1/4$ otherwise, and $a_0$ is either $0$ or $1/4-e$.

Here is the finite check used in this proof. Write $K=xz$, $H=B/4-K$. For $0\le u\le1$ take $J=Ku$ on the first interval and $J=K+Hu$ on the second. Then $e=J/B$ covers the required intervals. With $U=B(B-z-a_0)$ and $V=B(A-b_0)+J$, both positive, direct expansion gives
\[
\begin{aligned}
12ABUVG(e)={}&[(3-6x)AB-4AJ+12H(x-y)]UV\\
 &+6yAB(J-K)U+6xB^2(z-B/4)V .
\end{aligned}
\]
Substitute $x=151X/500$, $y=151Y/500$, $z=Z/4$ on the unit cube with fourth variable $u$. The procedure in Section~\ref{checks}, implemented in \file{certificates.py}, gives strictly positive Bernstein coefficients in all four cases. For each interval there are 480 coefficients when $a_0=1/4-e$ and 288 when $a_0=0$. This proves \eqref{slack} on the full domain.

\lead{Closing both cases.}
At $CCC$, \eqref{rec} gives coefficients between $(1-3p_i/2)/q_i$ and $1/q_i$, hence in $[3/4,3/2]$. They satisfy the triangle inequalities. For a fixed $k$, the small orbits that can use the allowance $\varepsilon-\eta_k$ belong to the other two parts, with total mass at most $2/3$. Integrating \eqref{three} gives total excess on $ACC$ cells at most
\[
 \tfrac23\sum_i\eta_i+\tfrac23\sum_k(\varepsilon-\eta_k)=2\varepsilon.
\]
All $AAA$ and $AAC$ capacities are tight. By \eqref{total}, enough capacity remains at $CCC$. This proves X and the upper bound in Z.

\subsection{A matching family and its minimum mass}\label{family}
For rational $p\in(p_*,1/3]$ take two orbits per part with proportions $p,1-p$ and put $w=p/(1-p)$. Use the same matrix, small orbit first, on every part pair:
\[
 \begin{pmatrix}1&(3-w)/4\\(3-w)/4&(3+w^2)/4\end{pmatrix}.
\]
Both weighted row sums equal $3/4$. Its small-to-distinguished density is below $3/4$, excluding X.

Average a certificate over the six permutations of the parts. This uses symmetry of the array alone. Write $\mu=\lambda_{AAA}$ and let $c$ be the common coefficient there. Denote the coefficients on $AAC$ by $(a,b,b)$ in the order $AA,AC,AC$ and on $ACC$ by $(d,d,h)$ in the order $AC,AC,CC$. Recursion gives
\[
 m_1=\lambda_{AAC}=1+w-w\mu,\qquad
 m_2=\lambda_{ACC}=(3-2w-5w^2)/4+w^2\mu .
\]
The capacity and budget conditions successively imply
\[
\begin{aligned}
 c&\ge2\mu/3,\quad a\le1+w-wc,\quad m_1\le a/2+(1-w)b/2,\\
 b&\ge(1+w-4w\mu/3)/(1-w),\quad d\le1+w-wb,\quad h\le2d,\\
 m_2&\le (2-w+w^2)d/2 .
\end{aligned}
\]
Substitute the lower bound for $b$ into the upper bound for $d$ and multiply the resulting inequality for $m_2$ by $4(1-w)$. This gives
\[
 0\le D(w)+C(w)\mu,\quad
 D(w)=1-w-w^2-3w^3-4w^4,\quad C(w)=4w^2(1+w+2w^2)/3 .
\]
Since $(1-p)^4D(w)=F_0(p)<0$, zero mass is impossible. Letting rational $p$ decrease to $p_*$ proves the other half of Z.

In fact $\mu_{\min}=-D/C$. This lies in $(0,3/2)$ because $D+3C/2=(1-w)(1+w^2)>0$. Set the displayed bounds to equality. Then $1\le a\le1+w$, $b\ge1$, and $0<d\le1$ by the equation for $m_2$ and the budget for $d$. Thus $a\le2b$, $h=2d$ and the common final coefficient $1+w-wh$ is at least $1-w$. The last capacity is tight by \eqref{total}.

\lead{The eight-cell test.}
For $p=1/3$, the four masses at the minimum are
\[
 (\lambda_{AAA},\lambda_{AAC},\lambda_{ACC},\lambda_{CCC})
 =(9/16,39/32,21/64,135/128).
\]
All pair densities exceed $1/2$, so every certificate must exhaust every budget and capacity. Indeed the expected capacity is at most $3/4$, equal to the expected mass, and all budget multipliers are positive. Thus for any feasible $\mu=3k/2$ symmetry forces $c=k$, $a=3/2-k/2$ and $b=3-2k$. Now $a\le2b$ gives $k\le9/7$, while the minimum gives $k\ge3/8$.

\section{Positive mass and exceptional triples}\label{positive}
Assume $q\ge2/3$ and $d(v)=\rho n$ for every vertex. Normalize each pair density to $r^*=3r/(4\rho)$, so all row sums are $3/4$. For this section we omit the star. On small triples write $h_i=r_i-1/2$, $H=\sum h_i$. A line fixes two small orbits and samples the third coordinate $k$ conditionally among small orbits, with probabilities proportional to size. Write $\E_k^A$ for this expectation, using zero for an empty sum or event probability.

\res{P}{If each small pair has normalized density at least $1/8$ and every small triple has $H\ge0$, there is a certificate with normalized small-triple mass $3H/8$. The multiplier is the smallest uniform one for this linear rule.}
\res{P$'$}{Let $\alpha=3/8$ and $\delta=1/32$. A certificate with normalized small-triple mass $\alpha H_+$ exists if every line satisfies}
\begin{equation}\label{exception}
 \Pr_k^A(H<0)\le\delta,\qquad \alpha p_k\E_k^A H_+\le r_k .
\end{equation}
To return to the graph, multiply all masses by $a_*=4\rho/3$ and keep the coefficients. The actual capacity equals $a_*$ times the normalized capacity plus $(a_*-1)\sum_iL_i/2$, so feasibility is preserved. Since $H_+\le r_k+1/2$, the second condition in \eqref{exception} follows from $r_k\ge1/14$. Theorem P follows from P$'$. The eight-cell example lies in P and forces $\alpha\ge(9/16)/(3/2)=3/8$.

\subsection{Filling cells with at most one distinguished orbit}
Set $\gamma=1-\alpha$, $I=\mathbf1_{\{H<0\}}$. On $AAA$ take $L_i=\alpha(1-I)$ and $\lambda=\alpha H_+$. In particular at $H=0$ the coefficients remain $\alpha$.

For a cell $(S,T,C_k)$ put $p=p_k$, $q=1-p$, $\ell=\E_k^A w$ where $w=H-h_k$. The row sums give $q(r_i+r_j-1)=1/2-p\ell\ge1/6$. Take
\[
\begin{aligned}
 \lambda&=(r_k-\alpha p\E_k^A H_+)/q,\quad
 L_k=(1-\alpha p+\alpha p\E_k^A I)/q,\\
 L_i&=L_j=\alpha+\frac{\gamma}{1-2p\ell}
                 +\frac{2\alpha p\E_k^A(Iw)}{1-2p\ell}.
\end{aligned}
\]
The marginal and budget are immediate. Solving the capacity equality for the two equal coefficients gives the second line, since removing the negative cells changes $\lambda-h_k L_k$ by $\alpha p\E_k^A(Iw)/q$. Equation \eqref{exception} ensures nonnegativity of the mass. As $|\ell|,|w|\le1$, the first two terms of $L_i$ sum to at least $3/4$ and the last has absolute value at most $3\delta/4$. Also $0\le L_k\le21/16+3\delta/16\le2L_i$.

\subsection{Filling a cell with two distinguished orbits}
Fix $S,C_j,C_k$ and write $x=p_j$, $y=p_k$, $A=1-x$, $B=1-y$. If $xy=0$, the budgets give both mixed coefficients equal to one, and taking the third equal to one gives equality in capacity by \eqref{acc}. Otherwise independently sample small $T,Z$ in parts $j,k$ under their conditional distributions. Write
\[
 d=h(S,T),\enspace g=h(S,Z),\enspace l=h(T,Z),\enspace
 (u,v,m)=\E(d,g,l),\enspace t=\E(l\mid Z),\enspace t'=\E(l\mid T),
\]
where $h(P,Q)=r(P,Q)-1/2$. Here $H=d+g+l$. With $f=\E I$ we have
\begin{equation}\label{err}
 f\le\delta,\qquad f\le2\delta(1-u-v),\qquad \max(u,v,m)\ge-\delta/2 .
\end{equation}
Indeed $I=1$ implies $d+g<1/2$, whence $I\le2I[(1/2-d)+(1/2-g)]$. Condition on $T$ for the first summand and $Z$ for the second. The last bound follows from $\E H\ge-3f/2$.

Set
\[
\begin{aligned}
 U&=\E\frac{u+t}{1-2x(u+t)}, & D_U&=\alpha\E\frac{I(d+l)}{1-2x(u+t)},\\
 V&=\E\frac{v+t'}{1-2y(v+t')}, & D_V&=\alpha\E\frac{I(g+l)}{1-2y(v+t')}.
\end{aligned}
\]
Summing the preceding coefficients along the relevant lines gives
\[
 a=L_k=1-\frac{2xy}{B}(\gamma U+D_U),\qquad
 b=L_j=1-\frac{2xy}{A}(\gamma V+D_V).
\]
All denominators in the expectations are at least $1/3$. Thus $U,V\le3$, $|D_U|,|D_V|\le9f/8$, and $a,b\ge3/8-3\delta/8>0$. The row sums and \eqref{acc} give
\[
\begin{aligned}
 P&=AB(r(C_j,C_k)-1/2)=(1-x-y)/4+xym,\\
 AB\lambda&=3/4-(x+y)/2-xu-yv+\alpha xy\E H_+ .
\end{aligned}
\]
We have $P\ge1/36$ and $P/A,P/B\le1/4$. Set $L_i=N/P$, where
\begin{align*}
 N&=AB\lambda-(1/4-xu)Ba-(1/4-yv)Ab=P+xy(\gamma T_0+D_T),\\
 T_0&=-(u+v+m)+(1/2-2xu)U+(1/2-2yv)V,\\
 D_T&=\alpha\E\{I[-H+K(d+l)+J(g+l)]\},\\
 K&=\frac{1/2-2xu}{1-2x(u+t)},\qquad
 J=\frac{1/2-2yv}{1-2y(v+t')}.
\end{align*}
These identities follow by substituting $a,b$ and $H_+=H-IH$. The derivative of $K$ in $u$ is nonpositive, and that in $t$ is nonnegative. Taking opposite corners of $[-1/2,1/2]^2$ gives $1/6\le K\le5/6$ and likewise for $J$. The bracket equals $-(1-K)d-(1-J)g+(K+J-1)l$, of absolute value at most $(5/6+5/6+2/3)/2=7/6$. Thus $|D_T|\le7f/16$.

Relative to the expressions with all $D$ terms set to zero, each of $P(a+b)-N$ and $N\pm P(a-b)$ changes by at most
\[
 xyf\left(7/16+2(1/4)(9/8)+2(1/4)(9/8)\right)=25xyf/16.
\]
The change in $3P-2N$ is at most $7xyf/8$.

\subsection{A finite verification of the three bounds}
By \eqref{err} it suffices to prove
\begin{align}
 P-\gamma xy[T_0+2P(U/B+V/A)]&\ge(25/8)\delta xy(1-u-v),\label{pu}\\
 P+\gamma xy[T_0+2P(U/B-V/A)]&\ge(25/16)\delta xy,\label{pl}\\
 P-2\gamma xy T_0&\ge(7/8)\delta xy .\label{pc}
\end{align}
Interchange $j,k$ in \eqref{pl} for the other lower bound. The function $(u+s)/(1-2x(u+s))$ has second derivative $4x/(1-2x(u+s))^3\ge0$. Jensen's inequality and the chord between $l_0=-1/2$ and $h_0=1/2$ give
\[
 U_-=\frac{u+m}{1-2x(u+m)}\le U\le
 U_+=\frac{u+m-2x(u+l_0)(u+h_0)}
 {(1-2x(u+l_0))(1-2x(u+h_0))}.
\]
Use $y,v$ in place of $x,u$ for $V_\pm$. The inequalities are affine in $U,V$. Use both upper endpoints for \eqref{pu} and \eqref{pc}, since $1/2-2xu$ and $1/2-2yv$ are positive. For \eqref{pl} the coefficient of $U$ is nonnegative, so use $U_-$ with each endpoint of $V$.

Each normalized row has missing mass $1/4$. Averaging gives $x(1/2-m),y(1/2-m)\le1/4$. Thus it suffices to take $u,v\in[-1/2,1/2]$ on the boxes
\[
 (x,y,m)\in[0,5/16]^2\times[-1/2,1/2]
 \quad\text{or}\quad [0,1/3]^2\times[-3/10,1/2].
\]
For \eqref{pc} intersect each box with $u\ge-1/64$ or $m\ge-1/64$. The alternative $v\ge-1/64$ is covered by symmetry. Multiply by the two positive expectation denominators and, for \eqref{pu} and \eqref{pl}, also by $AB$. The exact check in \file{relaxed.py} gives the following counts of Bernstein coefficients.
\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Per box & Upper & Lower $--$ & Lower $-+$ & Cap $u$ & Cap $m$\\
\midrule
Positions & 1200 & 256 & 480 & 288 & 288\\
Zeros in first box & 0&0&0&0&0\\
Zeros in second box & 1&0&0&0&0\\
\bottomrule
\end{tabular}
\end{center}
All 5,023 remaining coefficients are positive. Hence $|a-b|\le L_i\le a+b$ and $L_i\le3/2$. The mass is nonnegative by capacity equality and $1/4-xu,1/4-yv\ge1/12$. At $CCC$ the coefficients again lie in $[3/4,3/2]$, and \eqref{total} finishes the proof. The independent check for P in \file{positive_bounds.py} uses $\delta=0$, $l_0=-3/8$, the single box $[0,1/3]^2\times[-3/8,1/2]^3$ and the cap restrictions $u\ge0$ or $m\ge0$. It has 1,987 positions and one zero.

\subsection{Sharpness and examples}\label{eighteen}
Give the first two parts orbit masses $(2/3,1/6,1/6)$ and the third $(2/3,1/3)$, with the distinguished orbit first. The small pairs between parts one and two have diagonal density $r$ and off-diagonal density 1. All other small pairs are complete. Completing to row and column mean $3/4$ gives mixed and distinguished densities $7/8-r/4,11/16+r/8$ between the first two parts and $5/8,13/16$ for the other two matrices. For $0\le r\le1/8$ all entries are legal. A diagonal pair requires $(r+1/2)/8\le r$ in \eqref{exception}, precisely $r\ge1/14$. Thus the uniform cutoff $1/14$ is sharp for the prescribed rule. At $r=1/8$, the coefficients all equal to one would give capacity $-1/8$ on a diagonal pair with $C_3$. Our mass there is $9/128$.

For a strict extension take proportions $(2/3,1/96,31/96)$ on each part with small labels $S,T$. On each part pair prescribe $r_{SS}=0$, $r_{ST}=r_{TS}=3/4$, $r_{TT}=1$. The mixed densities are $195/256$ and $161/256$. The last entry is determined by the row mean $3/4$. Only $SSS$ is exceptional, with conditional frequency $1/32$ on an $SS$ line. There $H_+$ vanishes identically. The other lines have pair densities at least $3/4$. This proves strict inclusion of P in P$'$. We make no optimality claim for $1/32$.

\section{What an empty pair forces}
We now work at degree $3n/4$. Consider the rule on small triples
\begin{equation}\label{bad}
 \lambda=a_0 H_++b_0\min_i h_i .
\end{equation}
The minimum here can be negative. Taking its positive part will change the problem.

\subsection{Two examples and an exact rectangle}
For the eight-cell example in Section~\ref{family} and the eighteen-cell example of Section~\ref{eighteen} with $r=1/8$, put $c_0=a_0+b_0/3$ and $d_0=a_0-3b_0/5$.
\begin{proposition}
Both examples admit certificates with \eqref{bad} for the same two real parameters exactly when
\[
 3/8\le c_0\le9/7,\qquad 0\le d_0\le3/5 .
\]
\end{proposition}
\begin{proof}
On a complete triple the mass is $3c_0/2$, so the first interval follows from the eight-cell test. At densities $(1,1,1/8)$ the mass is $5d_0/8$, and one third of it must lie between zero and $1/8$ by the marginal, proving the second interval.

For sufficiency the following finite construction, evaluated by \file{rectangle.py}, checks the four corners. On small triples take all three coefficients equal to $c_0$ or $d_0$ according to the two types above. Apply \eqref{rec} in increasing order of distinguished coordinates. With one distinguished coordinate $i$, set both unfilled coefficients to $(\lambda-L_i h_i)/(h_j+h_k)$. With a single small coordinate $i$, set $L_i=(\lambda-L_jh_j-L_kh_k)/h_i$. The divisors are positive on these cells. The final cell is fully determined. Direct rational substitution on the $4(8+18)=104$ cells checks all marginal and budget equalities, nonnegativity, triangle inequalities and capacity equality. Convex combinations with the product of the two linear interpolation weights prove the assertion throughout the rectangle.
\end{proof}
The inverse change is $a_0=(9c_0+5d_0)/14$, $b_0=15(c_0-d_0)/14$. A different example already rules out graph-independent parameters. In each part give labels $C,1,2$ masses $2/3,1/6,1/6$. Between the first two parts use diagonal zero and off-diagonal one on small pairs. From either of these parts every small label has density $j/2$ to label $j$ of the third part. Filling to mean $3/4$ gives mixed densities $7/8$ between the first two parts, $3/4$ from their small labels to the last distinguished orbit and $7/8,5/8$ in the reverse direction. Distinguished densities are $11/16,3/4,3/4$. A zero marginal forces zero on the entire line, including the cells $(1,1,1)$ and $(1,1,2)$. Thus $-b_0/2=(a_0-b_0)/2=0$, incompatible with the first interval.

\subsection{One graph excludes every parameter choice}\label{single}
\begin{proposition}
There is a graph with 384 vertices per part and common partite degree 288 admitting an orbit certificate but no certificate satisfying \eqref{bad}, even with parameters chosen after seeing the graph.
\end{proposition}
\begin{proof}
Use labels $S,B,C$ of sizes $16,112,256$ and the same matrix on every part pair:
\[
 (s,b,q)=(1/24,7/24,2/3),\qquad
 R_0=\begin{pmatrix}
 0&1&11/16\\1&1&5/8\\11/16&5/8&207/256
 \end{pmatrix}.
\]
The weighted row means are $3/4$. Number each block cyclically. For blocks $U,V$ use the directed difference modulo $m=\gcd(|U|,|V|)$ and join differences smaller than $mR_0(U,V)$, an integer for each pair. Simultaneous translation by one preserves every edge and acts transitively on each block. The zero $SS$ marginal forces zero mass on $SSS$ and $SSB$. Their density triples are $(0,0,0)$ and $(0,1,1)$, so \eqref{bad} again forces both parameters to vanish.

Let $\mu=\lambda_{BBB}$, let $\nu$ be the mean over the three permutations of $SBB$, and put $W=7\mu+\nu$. Average the array over permutations of the parts. The input array has this symmetry even if the graph does not. Both $\mu$ and $\nu$ are unchanged. In $BBC$ write $a$ for the $BB$ coefficient and $z$ for each $BC$ coefficient. Then
\[
 m_1=\lambda_{BBC}=(1-s\nu-b\mu)/q=3/2-W/16,\quad
 a\le3/2,\quad m_1\le a/2+z/4 .
\]
Thus $z\ge3-W/4$. In $BCC$ write $d$ for each $BC$ coefficient. Ignoring the nonnegative budget spent in $SBC$ gives $d\le(1-bz)/q\le3/16+7W/64$. The $CC$ coefficient is at most $2d$. Also $\lambda_{SBC}\le1/q$ by the $SB$ marginal. Consequently
\[
 \frac3{16}+\frac{7W}{256}
 =\frac{5/8-s/q-bm_1}{q}\le\lambda_{BCC}
 \le \left(\frac14+2\frac{79}{256}\right)d
 \le\frac{111}{128}\left(\frac3{16}+\frac{7W}{64}\right).
\]
Multiplying by 8192 and rearranging gives $553W\ge204$. This excludes zero mass on all small triples.

The following feasible certificate completes the proof. Equal pairs in a row carry equal coefficients. All permutations of a row are understood.
\begin{center}\small
\begin{tabular}{@{}lrl@{}}
\toprule
Cell & Mass & Coefficients\\\midrule
$SSS,SSB,SBB$&0& all zero\\
$BBB$&$9/7$& $L_{BB}=6/7$\\
$SSC$&0&$L_{SS}=3/2,\ L_{SC}=2$\\
$SBC$&$3/2$&$L_{SB}=3/2,\ L_{SC}=2,\ L_{BC}=3$\\
$BBC$&$15/16$&$L_{BB}=9/8,\ L_{BC}=3/2$\\
$SCC$&$3/8$&$L_{SC}=1/2,\ L_{CC}=48/79$\\
$BCC$&$111/256$&$L_{BC}=21/32,\ L_{CC}=69/79$\\
$CCC$&$4095/4096$&$L_{CC}=1365/1264$\\
\bottomrule
\end{tabular}
\end{center}
In every row the largest coefficient is at most the sum of the other two and the capacity equals the mass. Along the six lines $SS,SB,SC,BB,BC,CC$ the mass sums with integer weights $1,7,16$ are $(0,24,33/2,24,15,621/32)$, precisely 24 times the required densities. Each corresponding coefficient sum is 24.
\end{proof}

The example forces at least one of the $BBB,SBB$ cells to have positive mass. If a rule depends only on the density triple then all four masses agree. Since $SSB$ has $H_+=1/2$ but zero marginal, adding any nonzero multiple of $H_+$ to a multiple of $(\min_i h_i)_+$ also fails on this graph. This suggests studying the latter term alone.

\section{A common diagonal density}\label{block}
Suppose $d(v)=3n/4$ and $q_i\ge2/3$. Label small orbits by special labels $S_j$ and at most one free label $B$ per part. Use zero mass for absent labels. Every small pair across parts is complete except for pairs with the same special label, which have common density $\theta\in[0,1]$. This includes $BB$ among the complete pairs. For every small triple prescribe
\begin{equation}\label{pure}
 \lambda=c\,(\min_i h_i)_+,\qquad h_i=r_i-1/2 .
\end{equation}

\res{M$_\theta$}{Suppose the three parts have matching labels and proportions. For each fixed $\theta$, the constants for which \eqref{pure} extends to a certificate on every such input are exactly $9/8\le c\le27/7$.}
\res{M}{The preceding assertion holds in particular for empty special diagonal blocks, $\theta=0$.}
\res{U}{The distinguished proportions and individual label masses may differ among the parts. Suppose each special label occupies at most half the total small mass in its own part. Then every $c\in[3/2,27/7]$ is sufficient in \eqref{pure}.}

The upper endpoint in U is necessary, but we have no matching lower bound for this family. An empty set of special labels is permitted. In finite graphs any nonempty prescribed block has rational density. The sufficient inequalities below hold on the corresponding real domains.

\subsection{Local formulas}
Use the distinguished mass as unit separately in each part. For one part write
\[
 w=(1-q_i)/q_i,\quad g=1+w,\quad h=(1-w)/4,\quad
 a=1-\theta,\quad r=(1-2a)_+,\quad k=c/3,\quad t=3k/2 .
\]
Here $w\le1/2$. For a small label $U$, let $x(U)$ denote the relative mass of the matching special label in this part, with $x(B)=0$ even if the free label has positive mass. The row sum gives
\[
 r(U,C_i)=1/2+h+a x(U).
\]
In this section $r$ with arguments denotes a density. Thus $a x(U)\le g/4$ whenever $U$ occurs in another part. Write $\ell=3kr/(2+r)$ and $\tau=(4a-2)_+$. At $a=1/2$ either branch below works if used consistently.

\lead{Three small orbits.}
Count repeats of special labels only. With no repeat, use mass $t$ and all coefficients $k$. With a repeat use mass $tr$. If $a\ge1/2$ use zero coefficients on repeated cells. For $a\le1/2$, use the common coefficient $k$ on a triple repeat and $\ell$ on an exact double repeat. In the latter branch the sums of centered densities are $3r/2$ and $(2+r)/2$, respectively. These assignments give equality in capacity and satisfy \eqref{pure}.

\lead{One distinguished orbit.}
In $(U,V,C)$ all relative masses below refer to the part of $C$. Write $x=x(U)$. In these units the budget is $g$ and the target marginal is $g$ times the pair density.

If $U=V$ is special, put
\[
 A=\begin{cases}g-kx-\ell(w-x)&a\le1/2,\\g&a\ge1/2,\end{cases}
 \qquad Z(x)=\frac{g(1-a)-trw-A(1/2-a)}{2(h+ax)} .
\]
Use $\lambda=g(1-a)-trw$, $L_{UV}=A$, $L_{UC}=L_{VC}=Z(x)$. All small completions have mass $tr$. Here $A\ge g-kw>0$ and $\lambda\ge0$ because $r\le1-a$ and $g-tw>0$. On the sparse branch $a\ge1/2$, $Z=g/[4(h+ax)]$ gives $2Z\ge A$. The dense branch is checked below.

If the pair is complete by the label rule, put $j=x(V)$ and $v=x+j$. The relative mass of small completions producing a repeat is $v$. Thus
\[
 \lambda=g-t(w-v)-trv,\qquad L_{UV}=g-k(w-v)-\ell v .
\]
Set $L_{UC}=F_x(j)$ and $L_{VC}=F_j(x)$, where
\begin{equation}\label{tilt}
 F_x(j)=\frac{g/2-k(w-v)-(tr-\ell/2)v+\tau(j-x)(h+aj)}{2h+av}.
\end{equation}
The two extra terms cancel after weighting by $h+ax$ and $h+aj$, giving capacity equality. Their effect on the coefficient difference is $\tau(j-x)$. If $\tau>0$ then $\ell=0$ and $|\tau(j-x)|\le2v\le g-k(w-v)$ since $k\le2$ and $2w\le g$. Otherwise the difference is zero. Both $\lambda$ and $L_{UV}$ are positive. The sum inequality $F_x(j)+F_j(x)\ge L_{UV}$ is verified in Section~\ref{matched}. Together these checks imply nonnegativity and all triangle inequalities.

\subsection{Matched profiles}\label{matched}
Fix a cell $UCC$, write $x=x(U)$, $y=w-x$, and let $m_V$ be the relative mass of label $V$, including the free label. The sum below runs over $V$ that do not repeat a special label with $U$. Define
\[
 z=\frac{\sum_V m_V x(V)}{y}
 =\frac{\sum_i x(S_i)^2-x^2}{y}
\]
when $y>0$, and set $z=0$ otherwise. Then $0\le z\le y$. Completing the distinguished row gives
\[
 R=r(C,C)-1/2=(1+w^2)/4-a(x^2+yz)\ge h>0,
\]
since $\sum_i a x(S_i)^2\le gw/4$. The budgets, mass and capacity determine
\begin{align*}
 d=L_{UC}&=g-xZ(x)-\sum_V m_V F_x(x(V)),\\
 m=\lambda_{UCC}&=g(3/4-5w/4+2ax)+t[rw^2+(1-r)y(y-z)],\\
 e=L_{CC}&=[m-2(h+ax)d]/R .
\end{align*}
Indeed the total relative mass of pairs avoiding every repeat with $U$ and each other is $y^2-yz$. Use this in \eqref{acc} after multiplying by $g^2$. In particular $m>0$ since $3/4-5w/4\ge1/8$.

For fixed $x$ the function $F_x(j)$ is a quadratic or lower degree polynomial divided by a positive affine function. Polynomial division gives an affine function plus a constant times a reciprocal if the denominator is nonconstant. In either case the function is convex or concave on the entire interval. Jensen's inequality and the chord on $[0,y]$ therefore put $d$ between
\begin{align*}
 d_J&=g-xZ(x)-y F_x(z),\\
 d_C&=g-xZ(x)-(y-z)F_x(0)-zF_x(y).
\end{align*}
The endpoints coincide if $y=0$. It suffices to verify
\begin{equation}\label{matchineq}
 2(h+ax)d\le m\le2(R+h+ax)d
\end{equation}
at both endpoints. These inequalities give $d>0$ and $0\le e\le2d$. After substitution each difference is affine in $k$, so only $3/8$ and $9/7$ need checking.

\subhead{Exact check for the common density}
Use four nonnegative variables $X,Y,U_0,V_0$ of sum $T=1$. Put
\[
 x=X/2,\qquad z=Y/2,\qquad y=(Y+U_0)/2,\qquad
 a=M/2\ \text{or}\ (1+M)/2,\quad M\in[0,1].
\]
This covers the full range because the inverse coordinates are $2x,2z,2(y-z),1-2x-2y$. The same substitution with $j=z$ covers the one-distinguished-orbit test in \eqref{tilt}.

Take $D=2+r$ on the dense branch and $D=1$ on the sparse branch, so $\ell=3kr/D$. Set $Z_0=2(h+ax)$ and $B_j=2h+a(x+j)$. Then $Z(x)$ and $F_x(j)$ have positive denominators $DZ_0$ and $DB_j$. The following table gives the differences after specifying the positive factors used to clear denominators.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Test & Difference & Factor \\
\midrule
Same label, dense & $2Z(x)-A$ & $DZ_0$\\
Other pair & $F_x(z)+F_z(x)-L_{UV}$ & $DB_z$\\
Lower & $m-2(h+ax)d$ & $DZ_0 B$\\
Upper & $2(R+h+ax)d-m$ & $DZ_0 B$\\
\bottomrule
\end{tabular}
\end{center}
Here $B=B_z$ at $d_J$ and $B=B_0 B_y$ at $d_C$. Homogenize in the four simplex coordinates by replacing unit factors with $T$. Multiply the sparse other-pair polynomial once more by $T$. From the two sparse upper polynomials subtract, in order $J,C$,
\[
 \frac9{32}X^5 M^4(g/4-ax),\qquad
 \frac{27}{128}X^6 M^5(g/4-ax),
\]
where the homogeneous $g$ is $T+x+y$. The subtractions strengthen the inequalities on valid data because $h+ax\le1/2$.

For each monomial in the four simplex variables, take its coefficient polynomial $\sum_i b_i M^i$. With common degree bound $d_0$ its coefficients in the basis $M^j(1-M)^{d_0-j}$ are $\sum_{i\le j}b_i\binom{d_0-i}{j-i}$, by expanding $1=(M+1-M)^{d_0-i}$. At simplex degree $n_0$ there are $\binom{n_0+3}{3}(d_0+1)$ positions including missing terms. In \file{theta_bounds.py} all 8,344 positions are nonnegative, with 8,225 positive and 119 zero. All basis functions are nonnegative. This proves the one-distinguished-orbit checks and \eqref{matchineq}.

The final three coefficients coincide by symmetry. Each equals $g-\sum_U m_Ue(U)$, at least $g(1-2w)\ge0$ since $e\le2d\le2g$. The marginal and the last capacity now follow from \eqref{ccc} and \eqref{total}. This establishes sufficiency in M$_\theta$ and hence M.

\subhead{Why the endpoints do not move}
With only the free small label at $q=2/3$, the eight-cell test requires $3/8\le k\le9/7$ independently of $\theta$. Multiplying by three gives the claimed interval. Even if one special label is required, fix a rational $\theta$ and give it relative mass $\epsilon>0$, reducing the free mass from $1/2$ to $1/2-\epsilon$. All entries are legal for sufficiently small rational $\epsilon$. On the eight cells using only the free and distinguished labels, all coefficients are bounded by their budgets since the averaged coordinate has mass bounded away from zero. The same holds for the masses by the marginals. Take a convergent subsequence as $\epsilon$ decreases to zero. The marginal contribution of a disappearing label vanishes because its cell mass is bounded using a different, surviving coordinate. For budgets discard the nonnegative disappearing contribution. The remaining inequalities are closed, giving a certificate for the original eight cells with unchanged $c$.

\lead{Comparison with the test graphs.}
The example in Section~\ref{single} has $x(S)=1/16$, free mass $7/16$ and $\theta=0$. Rule \eqref{pure} gives $\mu=\nu=c/2$ and $W=4c$. The eighteen-cell example lies outside the matched family but corresponds to $(c_0,d_0)=(c/3,0)$ in the rectangle. Thus the three examples admit the rule simultaneously exactly for $9/8\le c\le27/7$.

\subsection{A second verification for empty diagonal blocks}
For completeness we record the original computation for M. At $a=1$ set the tilt $\tau$ in \eqref{tilt} to zero. Then
\[
 F_x(j)=F(x+j),\qquad
 F(v)=k+\frac{g(1-k)}{2(2h+v)},\qquad F(w)=1 .
\]
For full pairs put $l=w-v$. The triangle inequality reduces to
$g-2kl-(g-kl)(g/2-l)\ge0$. This is concave in $l$. Its endpoint values are $g(1-g/2)$ and $[g^2-kw(3+w)]/2\ge(7-13w-2w^2)/14\ge0$.

Now $x\le g/4$ and $z\le\min(y,(1+x)/3)$. To prove the second bound when $y>(1+x)/3$, put $b=g/4$. Then $b<y\le2b$. The sum of the squares of the remaining special masses is at most $b^2+(y-b)^2$. Indeed add any unused mass in pieces of size at most $b$ and repeatedly replace two entries $u,v$ in $(0,b)$ by $\min(b,u+v)$ and $(u+v-b)_+$. Each step reduces the number of interior entries and does not decrease the sum of squares. Finally
\[
 b^2+(y-b)^2-y(1+x)/3=(1+x-3y)(3+3x-5y)/24\le0 .
\]

Write $O=(0,0)$, $A=(1/3,0)$, $B=(3/8,1/8)$, $D=(1/8,3/8)$, $E=(0,1/3)$, $G=(0,1/2)$. Triangulate the domain into $OAB,OBD,ODE,EDG$. Use barycentric coordinates in each triangle and set $z=s y$ in the first three and $z=s(1+x)/3$ in the last, $0\le s\le1$. Use the two endpoints $d_J,d_C$ above with the untilted $F$. Clear the positive denominators of $Z$ and $F(x+z)$ or $F(x)$, respectively, using $F(w)=1$ in the chord expression. Homogenize separately in the three barycentric variables and the pair $(s,1-s)$. The two sides of \eqref{matchineq}, expressed as nonnegative differences, have bidegrees $(4,4)$ and $(5,5)$. For the four triangles, two values of $k$ and two endpoints, \file{blocks.py} checks $4\cdot2\cdot2(75+126)=3216$ ordinary monomial coefficients. Exactly two vanish and all others are positive.

\section{Unequal profiles}\label{unequal}
We prove U using the local formulas of Section~\ref{block}, including the tilt. Fix a small orbit $S$ opposite $C_j,C_k$. To avoid confusing the part index with the formula parameter, write $\kappa=c/3$ for the latter in this section. Use $w,g,h$ for part $j$ and $W,G,H$ for part $k$, so $G=1+W$, $H=(1-W)/4$. Put
\[
 x=x_j(S),\quad y=x_k(S),\quad p=w-x,\quad b=W-y,\quad
 u=h+ax,\quad v=H+ay .
\]
Here $p,b$ are local residual masses. Define $pbz=\sum_{S_i\ne S}x_j(S_i)x_k(S_i)$ over special labels. If $pb=0$, set $z=0$. Otherwise $0\le z\le1$ since the product of the two sums dominates the sum of products.

Subtracting the two small-orbit contributions from the total part-pair density and adding their intersection gives
\[
 R=r(C_j,C_k)-1/2=(1+wW)/4-a(xy+pbz)\ge(1-3wW)/4\ge1/16 .
\]
Let $d_j$ denote the coefficient for $SC_j$ in this cell. Its budget averages along part $k$, whereas its local functions $Z_j,F_{j,x}$ use the data of part $j$. Among labels in part $k$ not repeating $S$, with total mass $b$, the part-$j$ mass $x_j(V)$ has conditional mean $pz$ and lies in $[0,p]$. Hence
\[
 d_j=G-y Z_j(x)-b\,\E F_{j,x}(x_j(V))
\]
is between the following values:
\begin{align*}
 d_{j,J}&=G-yZ_j(x)-b F_{j,x}(pz),\\
 d_{j,C}&=G-yZ_j(x)-b[(1-z)F_{j,x}(0)+zF_{j,x}(p)] .
\end{align*}
An expectation multiplied by zero is omitted. Interchanging $(w,x,p)$ and $(W,y,b)$ gives both endpoints for $d_k$. Equation \eqref{acc} yields
\[
 m=\lambda_{S C_j C_k}
 =3gG/4-G(w-ax)-g(W-ay)
 +t[rwW+(1-r)pb(1-z)] ,
\]
where $t=3\kappa/2$. Here $pb(1-z)$ counts precisely the mass avoiding all repeats. Set $K=m-u d_j-v d_k$ and $e=L_{C_j C_k}=K/R$. We verify
\begin{equation}\label{four}
  R|d_j-d_k|\le K\le R(d_j+d_k),\qquad K\le3R/2 .
\end{equation}
These imply $d_j+d_k\ge|d_j-d_k|$, hence nonnegativity of both coefficients. They also give $|d_j-d_k|\le e\le d_j+d_k$, $e\le3/2$ and $m=u d_j+v d_k+Re\ge0$.

\subsection{Where the half-mass hypothesis enters}
Split the absolute value into two linear constraints. All four inequalities are affine in the two coefficients. We may test the four pairs of endpoints, after which each difference is affine in $\kappa$. Take $\kappa=1/2,9/7$. Parameterize a six-dimensional unit cube by
\[
 w=M/2,\quad W=N/2,\quad x=wX/2,\quad y=WY/2,\quad
 z=U_0,\quad a=V_0/2\ \text{or}\ (1+V_0)/2.
\]
It is precisely here that we use $x\le w/2$ and $y\le W/2$. The earlier lower bound on $R$ does not require them. At zero total mass choose the corresponding parameter to be zero. The density constraint $ax\le g/4$ alone would allow $w=1/2$, $a=1$, $x=3/8$, outside the box.

With the positive denominators of Section~\ref{matched}, write $d_j=A/(DB)$ and $d_k=C/(DE)$. Each of $B,E$ is the product of the local $Z_0$ with one or two local $F$ denominators. Multiplying by $DBE$ gives the numerator $K_0=mDBE-uAE-vCB$. The tests in \file{unequal_bounds.py} are
\[
 K_0-R(AE-CB),\qquad R(AE+CB)-K_0,\qquad 3RDBE/2-K_0 .
\]
Check all four ordered endpoint combinations for the first expression. Exchanging the parts covers the reverse difference. Three combinations suffice for each symmetric expression. The resulting exact Bernstein counts are as follows.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Branch & $\kappa$ & Positions & Zeros\\\midrule
$\theta\ge1/2$ & $1/2$ & 175,856 & 4\\
$\theta\ge1/2$ & $9/7$ & 177,648 & 4\\
$\theta\le1/2$ & $1/2$ & 258,187 & 8\\
$\theta\le1/2$ & $9/7$ & 258,187 & 8\\\midrule
Total &&869,878&24\\
\bottomrule
\end{tabular}
\end{center}
Every other coefficient is positive, proving \eqref{four}. At $CCC$ the three remaining budgets give coefficients between $1-w_i/2$ and $1+w_i$ for $w_i=p_i/q_i$. They lie in $[3/4,3/2]$. Equations \eqref{ccc} and \eqref{total} give consistency, equality in capacity, and nonnegative mass. This proves U.

\lead{A limitation of this construction.}
Set $\theta=1/2$ and take $(B,S)$ masses in distinguished units equal to $(1/4,1/4),(1/2,0),(1/4,1/4)$ in the three parts. At $c=9/8$ the construction gives mass $57/128$ and coefficients $3/16,5/8,17/20$ at $(C_1,C_2,S_3)$. The largest exceeds the sum of the others by $3/80$. This rules out the particular assignment at that endpoint. A different assignment could still work.

\subhead{How the next two constructions use the budgets}
The preceding examples separate a prescribed mass formula from the existence of a certificate. The next two sections address existence. Both use the marginal recursion of Section~\ref{criterion}. They differ in how the coefficients are chosen when two labels are small.
\begin{center}
\small\renewcommand{\arraystretch}{1.35}
\begin{tabular}{@{}lp{.378\linewidth}p{.378\linewidth}@{}}
\toprule
Cell & Theorem A, Section~\ref{two} & Theorem B, Section~\ref{completeB}\\\midrule
$AAA$ & Activate a triple according to its densities and mixed neighbourhoods. & Use a cubic correction in the three degree increments.\\
$AAC$ & Reduce the budget of a small pair of density below $1/2$. & Use a coefficient depending on the size of the distinguished orbit.\\
$ACC$ & Bound the excess capacity forced by the triangle inequalities. & Interpolate between the minimum and maximum degrees.\\
$CCC$ & Pay for the integrated excess from the global budget. & Bound the remaining capacity by a quadratic calculation.\\
\bottomrule
\end{tabular}
\end{center}
\lead{Reading the indices.} In $(S_i,C_j,C_k)$, $L_k$ belongs to the pair $(S_i,C_j)$ and its budget averages over coordinate $k$. In $(S_i,S_j,C_k)$, $L_k$ belongs to the pair $(S_i,S_j)$. In both cases the omitted coordinate determines which budget is used. A budget is an average over the entire part. Conditional averages over the small labels alone require the additional factor $p_i$.

\lead{Verification.} Section~\ref{two} needs the three finite sign checks in \file{two_thirds.py}. The proof of Section~\ref{completeB} can be checked entirely by hand. Section~\ref{checks} separates these calculations from tests on individual density arrays.

\newpage
\section{A certificate at two thirds}\label{two}
\res{A}{Under the standing assumptions, if every $q_i\ge2/3$, then the weighted orbit certificate exists. In particular $G$ admits a fractional triangle decomposition.}

We give a computer-assisted proof. The finite polynomial inequalities are specified below and implemented in \file{two_thirds.py}. We first construct the certificate and then prove the estimates required at cells with two distinguished coordinates.

\subhead{Reduction to equal masses}
Split each distinguished label into a label of mass $2/3$ and, if necessary, a small label carrying the remainder. Copy all incident densities to both labels. This is a refinement of a probability space, so no new automorphisms are needed. Conditional expectation of each certificate function given the three original labels preserves all pointwise linear inequalities since the densities are constant on each fibre. Averaging over one original coordinate then gives the original marginal and budget by the tower property. We work with $p_i=1/3$ and $q_i=2/3$ in this section.

\subhead{Notation for a small orbit}
For $S\subset A_i$ define
\[
 e_S=12(d(S)/n-3/4),\qquad
 a_{Sj}=4-12q_j(1-r(S,C_j)).
\]
Here $r(U,V)$ is the density between labels. Write $\langle\cdot\rangle_j$ for conditional averaging on $A_j$ and use multiple subscripts for independent averages. Put $d_{Sj}=\langle1-r(S,T)\rangle_{T\subset A_j}$ and $d_{ij}=\langle d_{Sj}\rangle_i$. Counting missing edges gives
\[
 a_{Sj}=1+e_S+4d_{Sj},\qquad 1+e_S\le a_{Sj}\le4.
\]
Set $\varepsilon=\rho-3/4$, $\eta_i=\int_{A_i}(d(v)/n-3/4)$, $\delta_i=36(\varepsilon-\eta_i)\ge0$ and $\beta=9/16$.

\subhead{Mass on small triples}
For a small triple $(S_1,S_2,S_3)$ mark coordinate $k$ if $a_{S_i k}+a_{S_j k}>6$. Activate the triple if all $r_i\ge3/5$ and at most one coordinate is marked. On an inactive triple put $\ell_i=0$ for every $i$. On an active triple use $(2/3,2/3,2/3)$ if unmarked, and otherwise use $1$ on the marked coordinate and $1/2$ on each other coordinate. Set
\[
 v_i=\ell_i(r_i-1/2),\qquad L_i=\beta\ell_i,\qquad
 \lambda=\beta\sum_i v_i.
\]
The triangle inequalities hold and capacity equals mass. Also $0\le\lambda\le\beta$. On an active triple all $v_i$ lie in $[1/20,1/2]$. We use \eqref{rec} for masses throughout. On $AAC$ the mass is nonnegative since either the small pair has density below $3/5$ and the whole line is inactive, or the subtracted integral is at most $\beta/3$. On $ACC$, \eqref{acc} gives a numerator at least $3/4-2/3$. On $CCC$, \eqref{ccc} and the estimate $\sum D_i-\sum m_{ij}\le2/3$ from the zero-mass construction give a numerator at least $3/4-2/3-\beta/27>0$.

\newpage
\subsection{Coefficients on a pair of small orbits}
For $1\le a,z\le4$ put
\[
 P(a)=\begin{cases}
 0 & a\le5/2,\\
 (5-a)(a-5/2)/(2a+5)&5/2\le a\le3,\\
 (4-a)/11 & a\ge3,
 \end{cases}
 \qquad B(a)=\frac{\pos{(a-1)(2-a)}}{2a+2},
\]
\[
 aK(a,z)=\frac{6+a-z}{2}+
 \frac{(4-z)P(a)-(4-a)P(z)+(z-1)B(a)-(a-1)B(z)}3 .
\]
In particular $aK(a,z)+zK(z,a)=6$. At $(S_i,S_j,C_k)$ write $a=a_{S_i k}, z=a_{S_j k}, x=r(S_i,S_j)$ and $d=(1/2-x)_+$. Set
\begin{align*}
 L_k&=(3-\beta\langle\ell_k\rangle_k)/2-3\mathbf1_{x<1/2}/8,\\
 L_j&=(1-d/2)K(a,z)-2\beta\langle v_i+v_j\rangle_k/a,\\
 L_i&=(1-d/2)K(z,a)-2\beta\langle v_i+v_j\rangle_k/z .
\end{align*}
The budget along $k$ is exactly one except for the reduction by $1/4$ if $x<1/2$. Multiplying capacity by $2/3$ gives
\[
 (x-1/2)(2L_k/3)+(aL_j+zL_i)/12
 =x-\beta\langle v_i+v_j+v_k\rangle_k/3.
\]
This is the required scaled mass, including when $d>0$.

\lead{Finite check I.}
For $d=0$ the coefficients are averages of triples
\[
 \left(K(a,z)-H/a,\ K(z,a)-H/z,\ (3-\beta\ell)/2\right),
 \qquad H=2\beta(2-\ell)u.
\]
Use $(\ell,u)=(0,0)$ for inactivity. Otherwise $\ell=\ell_k$ and $u=(v_i+v_j)/(2-\ell)$ belongs to $[1/10,1/2]$. Use $\ell=1$ anywhere and $\ell=1/2,2/3$ only for $a+z\le6$. The routine \file{mixed} checks that the sum of the first two entries is at least the last, and their absolute difference is at most the last, by symmetry and endpoint checks in $u$. These imply nonnegativity. It also checks $|K(a,z)-K(z,a)|\le9/8$. When $d>0$, the first two entries are multiplied from their inactive values by $1-d/2\in[3/4,1]$ and the last is $9/8$. The same inequalities follow.

\lead{How to reproduce the checks.}
Use breakpoints $1,2,5/2,3,7/2,4$ on both axes, clipping at $z=6-a$ where needed. On a clipped rectangle use $z=z_0+(6-a-z_0)Y$ with $0\le Y\le1$. In every check we clear positive denominators and use the coefficient test of Section~\ref{checks}. Shared endpoints agree. Zero-width boundary pieces are covered by continuity.

\newpage
\subsection{Reduction at a single small orbit}
Fix $S\subset A_i$. Write $a=a_{Sj}, b=a_{Sk}, e=e_S$ and put
\[
 k_0=5-4d_{jk}-36\eta_j,\quad y=5-4d_{jk}-36\eta_k,\quad
 r=16(r(C_j,C_k)-1/2).
\]
Then $r=k_0+\delta_k=y+\delta_j$ by counting edges between $C_j,C_k$. For $T\subset A_k$ put $z=a_{Tj}$. Since $\langle z\rangle_k=6-y$, we have $2\le y\le5$, and likewise $2\le k_0\le5$. Thus $2\le t=\max(k_0,y)\le r\le8$.

Define $E=\langle K(a,z)\rangle_k$ and $F$ by swapping $j,k$ and $a,b$. The actual conditional average of the coefficient on the pair $S,C_j$ over $A_k$ is
\[
 E'=E-2\beta(V_i+V_k)/a-J_a/2,\quad
 V_l=\langle v_l\rangle_{j,k},\quad
 J_a=\langle(1/2-r(S,T))_+K(a,z)\rangle_k.
\]
Define $F'=F-2\beta(V_i+V_j)/b-J_b/2$ by the same swap. The averaging coordinate is always the one omitted from the pair.

\lead{Bounds on the kernel.} For $2\le h\le5$ define
\begin{align*}
 U(a,h)&=\frac{a+h}{2a}+\frac{P(a)(h-2)+B(a)(5-h)}{3a},\\
 D(a,h)&=U(a,h)-\frac{4-a}{3a}\min\left\{\frac{5-h}{22},\frac{h-2}{11}\right\}
 -\frac{a-1}{3a}\min\left\{\frac{5-h}{4},\frac{h-2}{40}\right\}.
\end{align*}
We have $P(z)\le\min((z-1)/22,(4-z)/11)$ and $B(z)\le\min((z-1)/4,(4-z)/40)$. For the middle branch of $P$, clearing denominators reduces the two tests to $(z-3)(4z-15)\ge0$ and $(z-3)(6z-35)\ge0$ up to positive factors. For $B$ the second test uses $19z^2-57z+44>0$ on $[1,2]$. Averaging yields $D(a,y)\le E\le U(a,y)$, with $D(b,k_0)\le F\le U(b,k_0)$. Also $U$ increases in its second argument. Pointwise,
\[
 U(a,2)\le K(a,z)\le U(a,5)\le3.
\]
For the lower bound subtract $aU(a,2)$ and bound the difference below by $(4-z)(1/2-B(a)/3-(4-a)/33-(a-1)/120)\ge0$. The upper bound follows by dropping the two negative terms. In particular $0\le E',F'\le3$.

\lead{Remaining coefficients.} Put $L_k=(3-E')/2$, $L_j=(3-F')/2$ and
\[
 N=\lambda-L_k(r(S,C_j)-1/2)-L_j(r(S,C_k)-1/2),\qquad
 L_i=\max\{|L_j-L_k|,16N/r\}.
\]
The two mixed budgets are now full. By \eqref{acc}, $32N=-6-6e+2aE'+2bF'+8\beta\sum V_l$.

\newpage
\subsection{Two upper bounds on the last coefficient}
It suffices to prove $32N\le r(6-E'-F')$ and $32N\le3r$. Indeed the first is $16N/r\le L_j+L_k$, and the second ensures $L_i\le3/2$. Both right sides decrease weakly if $r$ is replaced by $t$. Write $S_0=t/(2a)$ and $T_0=t/(2b)$.

\lead{Finite check II.} For the first bound assume $a\le b$. Substitute $E',F'$, discard the favourable $J_a,J_b,6e$ terms and set
\begin{align*}
 U_0&=6+6t-(2a+t)U(a,t)-(2b+t)U(b,t),\\
 G&=(S_0+T_0)v_i+(T_0-1)v_j+(S_0-1)v_k.
\end{align*}
A lower bound for the required difference is $U_0+4\beta\langle G\rangle_{j,k}$, with an additional available term $(2b+t)(U(b,t)-U(b,k_0))$. Outside
\[
 1\le a\le3/2,\qquad 1\le b\le5/2,\qquad 4\le t\le5
\]
the routine \file{upper} checks $U_0+4\beta G\ge0$ at $v=0$ and the eight corners of $[1/20,1/2]^3$. It splits both spatial axes at $3/2,2,5/2,3$ and the last at $4$. The expression is affine in $v$.

\lead{The critical region.} Set $s=S_0+T_0$, $G_0=2(s-1)/3$, $d=\sum_l(1-r_l)$. Here $S_0\ge4/3$, $T_0\ge4/5$, $s\ge32/15$. On active triples $G\ge s/20-1/10\ge0$. Coordinate $j$ cannot be marked since $a+4<6$. Unless $k$ is marked, we have
\[
 G\ge G_0(1-5d/2).
\]
For inactivity some density is below $3/5$. For unmarked active triples the value at all densities one is $G_0$, and each loss coefficient is at most $2s/3\le5G_0/2$. With $i$ marked, the initial surplus is $(s+2)/12$. Only the coefficient $s$ of the $i$th loss may exceed $5G_0/2$, and $(2/5)(s-5G_0/2)_+\le(s+2)/12$.

Marking $k$ requires $b>2$ and $a_{S_jk}-1>5-b\ge5/2$. Its probability is at most $2(5-k_0)/5$. Also $\langle d\rangle_{j,k}\le(a+b+3-t)/4$. For $b>2$ the cost of substituting $t$ for $k_0$ in the probability bound is at most
\[
 4\beta G_0(2/5)(t-k_0)\le(33/20)(t-k_0).
\]
Here $s\le15/4$, whereas the available term is at least $(9/5)(t-k_0)$ since $P(b)=B(b)=0$. Thus it suffices to check
\[
 U_0+4\beta G_0\left(1-\frac58(a+b+3-t)-\frac25(5-t)\mathbf1_{b>2}\right)\ge0.
\]
This is the critical test in \file{upper}, with both one-sided expressions checked at the break.

\newpage
\lead{The bound $32N\le3t$.}
Substituting the mixed averages, it suffices to show
\[
 3t+6+6e-2aU(a,t)-2bU(b,t)\ge4\beta(V_j+V_k).
\]
On active triples $v_j+v_k\le(11/12)r_jr_k$. For fixed weights subtract the left side from the right and check the four corners of $[3/5,1]^2$ using weights $(1,1/2),(1/2,1),(2/3,2/3),(1/2,1/2)$. Independence of the two labels gives
\[
 V_j+V_k\le(11/192)(5-a+e)(5-b+e).
\]
The product grows by at most $8e$ from its value at zero, as $a,b\ge1+e$. This is covered by $6e$. The cap test in \file{upper} checks the resulting inequality at $e=0$ when $\min(a,b)\le19/5$, splitting at $2,5/2,3,19/5$.

If both parameters are at least $19/5$, then $2aU(a,t)\le4+t$ and the same holds for $b$. Activation requires either $a_{S_kj}\le6-a$ or $a_{S_jk}\le6-b$. Each event has probability at most $5(t-2)/9$ by averaging $4-a_{S_kj}$ or $4-a_{S_jk}$. The first event is independent of $r_k$, the second of $r_j$. Both of these densities have mean at most $3/10+e/4$. Hence
\[
 4\beta(V_j+V_k)\le4\beta\frac{11}{12}\frac{10}{9}(t-2)(3/10+e/4)
 \le t-2+6e ,
\]
as required.

\subsection{Charging the excess at a single small orbit}
Write $\sigma=(4/9)(\text{capacity}-\lambda)$ on $ACC$, which is nonnegative by construction. For a transfer coefficient $c$ define
\[
 T_c=c[(r-k_0)(b-e+y-6)+(r-y)(a-e+k_0-6)].
\]
We claim, for $c=1/2$, that
\begin{equation}\label{charge}
 72\sigma\le4e+2(2r-k_0-y)+T_c+aJ_a+bJ_b .
\end{equation}
The right side is nonnegative since $a-e,b-e\ge1$ and $k_0,y\ge2$. By the formula for $L_i$ the left side is $\max(0,r|E'-F'|-32N)$. We check $E'-F'$ and use the interchange of $j,k$ for the reverse direction.

Substitution cancels the terms involving $aJ_a+bJ_b$ and leaves a contribution $r(J_a-J_b)/2$ to the difference of the right and left sides. The kernel bounds and $(1/2-x)_+\le(1-x)/2$ for $x\in[0,1]$ give
\[
 J_a\ge U(a,2)(b-3-e)_+/4,\qquad J_b\le U(b,5)(a-1-e)/8.
\]

\newpage
\lead{Finite check III.}
Write $S'=r/(2a)$, $T'=r/(2b)$. It suffices by averaging to verify the following scalar inequality for $A=U(a,y)$ and $A=D(a,y)$, and $v$ either zero or in $[1/20,1/2]^3$:
\begin{align*}
 W_c={}&-6-2e+(2a-r)A+(2b+r)D(b,k_0)+2(2r-k_0-y)+T_c\\
 &+r\left(\frac{(b-3-e)_+U(a,2)}8-\frac{(a-1-e)U(b,5)}{16}\right)\\
 &+4\beta[(S'-T')v_i+(1-T')v_j+(1+S')v_k]\ge0 .
\end{align*}
Use $e=\min(a,b)-1$ since the expression decreases with $e$ for $c\ge0$, by $rU(b,5)/16\le3/2$. The spatial axes split at $2,5/2,3$ and along $b=a,b=a+2$. For fixed $r$, the expression is separately affine in $k_0,y$ on the pieces with endpoints $2,3,52/11,5$ truncated at $r$. Use the endpoints independently and split $r$ at $3,52/11,5$ in $[2,8]$. These give $21\cdot45$ boxes. The routine \file{transfer} computes the smaller of the two base coefficients and adds the smaller of zero and the sum of the three individual endpoint minima for the linear terms in $v$. This lower bound is taken separately at every coefficient position using common degrees and a common positive scale. All are nonnegative.

\lead{Exact interval for this scalar test.}
For the same domain the full interval is $13/33\le c\le113/192$. For sufficiency split the face $k_0=2,y=r$, $3\le r\le52/11$ once more at $7/2$. The slope in $c$ is independent of $A,v$. Intersecting the resulting linear inequalities on $c$ gives the stated interval. For necessity take $A=U(a,y)$ and $e=0$. At $(a,b,k_0,y,r)=(1,5/2,52/11,5,5)$ and $v=0$, $W_c=9(c-13/33)/22$. At $(1,1,2,2,8)$ and $(v_i,v_j,v_k)=(1/20,1/2,1/20)$, $W_c=36(113/192-c)$. The endpoints concern the enlarged scalar domain only.

\subhead{The final budget}
At $CCC$ the remaining coefficients lie in $[3/4,3/2]$ by $L_i\le3/2$ on $ACC$, so satisfy the triangle inequalities. Summing the integral of $4e+2(2r-k_0-y)$ over the three small parts gives $48\sum\eta_i+(4/3)\sum\delta_i=144\varepsilon$. For each fixed $k$, the mean of $b-e+y-6$ on $A_i$ is $4(d_{ik}-d_{jk})-36\eta_k$. Interchanging $i,j$ cancels the density terms. Thus $\sum_i\int_{A_i}T_c=-24c\sum_k\delta_k\eta_k\le0$.

Each unordered small pair of density $x$ contributes $3\cdot6(1/2-x)_+$ per unit of product mass to the integrated $J$ terms by the kernel identity. Dividing by $72$ gives exactly the extra capacity $(1/2-x)_+/4$ from its reduced budget. The total excess off $CCC$ therefore fits within the total available excess from \eqref{total} plus these budget corrections. The last cell has sufficient capacity, proving Theorem A.\hfill$\square$

\newpage
\section{Complete pairs outside the distinguished orbits}\label{completeB}
\res{B}{Suppose $q_i\ge3/5$ for each $i$ and every pair $A_i,A_j$ with $i\ne j$ is complete. Then $G$ has a fractional triangle decomposition.}

We prove this directly by a certificate. There is no equality requirement on the three proportions. Splitting a distinguished label here could destroy completeness, so we retain the actual masses throughout. Empty remainders contribute zero to integrals.

\subhead{Parameters and masses}
For a small orbit $S_i$ put $x_i=d(S_i)/n-3/4$, so $0\le x_i\le1/4$. Set $\eta_i=\int_{A_i} x_i$, $\varepsilon=\rho-3/4$ and $m=\max_i\eta_i$. We have $0\le\eta_i\le p_i/4$ and $m\le\varepsilon$. Completeness gives $q_j(1-r(S_i,C_j))=1/4-x_i$. Put
\begin{align*}
 w_i&=1/4-p_i/2,\qquad c_i=(3/2-p_i/2)/(3/4-p_i),\qquad g_i=c_iw_i,\\
 B_i&=1/4-(p_j+p_k)/4+p_jp_k/2,\qquad
 R_i=B_i+\varepsilon-\eta_j-\eta_k,\\
 D'_i&=(1-g_k)\eta_j+(1-g_j)\eta_k-\varepsilon-6\eta_j\eta_k .
\end{align*}
We use $D'_i$ to distinguish this correction from the integrated degree $D_i$. Counting edges gives $R_i=q_jq_k(r(C_j,C_k)-1/2)$. Since $B_i\ge13/100$, we have $3/100\le R_i\le q_jq_k/2$. Also
\[
 2/q_i\le c_i\le26/7,\qquad
 g_i-\left(\frac12-\frac{11p_i}{14}\right)
 =\frac{3p_i(2-5p_i)}{28(3/4-p_i)}\ge0.
\]

On $AAA$ put all $L_i=1$ and prescribe
\[
 \lambda=3/2-6(x_1x_2+x_2x_3+x_3x_1-12x_1x_2x_3).
\]
At the eight corners the mass is $9/8$ or $3/2$, so by separate affinity it lies between them. Capacity is $3/2$. Complete all other masses by \eqref{rec}. On $AAC$ the numerator is at least $1-3p_k/2$. On $ACC$ it is at least
\[
 3/4-p_j-p_k+(9/8)p_jp_k\ge13/100 .
\]
For $CCC$, \eqref{ccc} gives a numerator at least
\[
 3/4-(3/4)\sum p_i+\sum_{i<j}p_ip_j-(3/2)p_1p_2p_3+\varepsilon-\sum\eta_i .
\]
The polynomial in the $p_i$ decreases in each argument since its derivative is at most $-3/4+4/5-6/25<0$. Its minimum is $117/500$. As $\varepsilon-\sum\eta_i\ge-1/5$, the mass is positive.

\newpage
\subsection{Two small labels}
On $(S_i,S_j,C_k)$ put
\[
 L_k=1,\qquad L_i=1-c_kx_i(1-2x_j),\qquad L_j=1-c_kx_j(1-2x_i).
\]
Both mixed entries lie in $[0,1]$ and their sum is at least one since $x_i+x_j-4x_ix_j\le1/4$ and $c_k\le4$. The budget on the small pair is full.

Write $s=x_i+x_j$, $u=x_ix_j$, $p=p_k$, $c=c_k$, $g=g_k$, $h=\eta_k$. By substituting the small-triple integral, capacity minus mass multiplied by $q_k$ is
\[
 (1-g-6h)s-[6p+c(1+2p)-72h]u+2cus .
\]
This expression is affine in $h$. Using $0\le u\le s^2/4$, a sufficient condition at either endpoint is
\[
 (1-g-6h)/c\ge \frac1{32}\pos{1+2p+(6p-72h)/c}^2.
\]
Indeed for $s>0$ divide by $cs$. When the coefficient of $u$ is negative, minimize the resulting quadratic lower bound in $s$ by completing the square. When nonnegative drop that term. The case $s=0$ gives equality.

The function $1/c-w_k$ is concave in $p$ by differentiation, so it is at least its smaller endpoint value $57/260$. Also $p/c\le p(1-p)/2\le3/25$. At $h=0$ use $57/260>(63/25)^2/32$. At $h=p/4$ use $57/260-9/50>1/32$ and $2p-12p/c\le0$. This proves the claim without an extremum assumption on $x_i,x_j$.

\subsection{One small label}
Write $x=x_i$, $a=\eta_j$, $b=\eta_k$. On $(S_i,C_j,C_k)$ use
\begin{align*}
 L_j&=1+c_k a(1-2x)/q_j,\qquad L_k=1+c_j b(1-2x)/q_k,\\
 L_i&=(1-4x)(1+D'_i/R_i)+4x(5/8).
\end{align*}
The first two entries follow from the mixed budgets. To bound the third, note $g_j,g_k\ge13/70>37/200$. Assuming $a\ge b$ by exchange, we find
\begin{align*}
 D'_i-R_i/4
 &\le-13/400-(5/4)\varepsilon+(213/200)(a+b)-6ab\\
 &\le-13/400+(22/25)a-6a^2\le-7/30000.
\end{align*}
Here the coefficient of $b$ is positive, so we used $b\le a$.

\newpage
For a lower bound, $R_i+D'_i=B_i-g_k a-g_j b-6ab$. Since $R_i\le q_jq_k/2$,
\[
 R_i+D'_i-R_i(c_k a/q_j-c_j b/q_k)
 \ge B_i-c_k(3/4-p_k)a+(c_j/4-6a)b
\]
when the parenthesized difference on the left is nonnegative. Indeed substitute the upper bound on $R_i$ in the subtracted product. The last term is nonnegative by $c_j\ge2/q_j$, $a\le p_j/4$ and $3p_jq_j\le1$. The other terms are at least $(1/4-5p_j/8)(1-p_k)\ge0$. Interchange $j,k$ when the difference is negative. Thus
\[
 |c_k a/q_j-c_j b/q_k|\le1+D'_i/R_i\le5/4.
\]
At $x=0$ this proves the triangle inequalities. At $x=1/4$ the absolute difference is at most $(26/7)(1/10)/(2\cdot3/5)=13/42<5/8$ and the sum is at least two. Interpolation proves all pointwise coefficient conditions.

\lead{Capacity.} The mass on this cell is given by
\[
 q_jq_k\lambda=3/4+x-p_j-p_k+(3/2)p_jp_k
 -6[ab+x(p_ka+p_jb-12ab)] .
\]
Scaled capacity is $R_iL_i+q_j(w_k+x)L_j+q_k(w_j+x)L_k$. The difference is concave in $x$ since the two mixed coefficients are decreasing affine functions. At zero the difference vanishes by the formula for $D'_i$. At $1/4$ it equals
\begin{align*}
 &(1-p_j-p_k)/4+\varepsilon-a-b
 +(c_kq_ka+c_jq_jb)/4\\
 &\hspace{22mm}+6[(p_ka+p_jb)/4-2ab]-3R_i/8 .
\end{align*}
The square bracket is nonnegative since $p_k\ge4b$ and $p_j\ge4a$. Using $c_lq_l\ge2$ gives a lower bound
\[
 (1-p_j-p_k)/4-3B_i/8+5\varepsilon/8-(a+b)/8\ge1/800.
\]
Indeed the first two terms decrease to $1/800$ at $p_j=p_k=2/5$, and $a+b\le2\varepsilon$.

\subhead{The three distinguished labels}
The last budgets give
\[
 L_i=1-\big[(p_i-4\eta_i)D'_i/R_i-(3/2)\eta_i\big]/q_i .
\]
Since $-1\le D'_i/R_i\le1/4$, each entry lies in $[5/6,5/3]$, as required for the triangle inequalities.

\newpage
\subsection{A four-row calculation for the last cell}
Write $H=q_1q_2q_3(\text{capacity}-\lambda)$ at $CCC$. In sums indexed by $i$, the indices $j,k$ denote its two complements, each unordered pair occurring once. Substituting \eqref{ccc} and the last budgets gives
\begin{align*}
 H={}&2\varepsilon-\tfrac52\varepsilon\sum_i\eta_i+
 \sum_i\eta_j\eta_k(5-8g_i)\\
 &+\sum_i\eta_i\left[-\tfrac58-\tfrac38(p_j+p_k)+\tfrac34p_jp_k+p_jg_k+p_kg_j\right].
\end{align*}
The coefficient of $g_k$ is $p_j\eta_i+p_i\eta_j-8\eta_i\eta_j\ge0$. Replacing each $g_k$ by $1/2-11p_k/14$ gives
\begin{align*}
 H\ge{}&2\varepsilon-\tfrac52\varepsilon\sum_i\eta_i
 +\sum_i\eta_j\eta_k(1+44p_i/7)\\
 &+\sum_i\eta_i\left[-\tfrac58+(p_j+p_k)/8-23p_jp_k/28\right].
\end{align*}
The coefficient of $\varepsilon$ is positive. Substitute $m=\max_i\eta_i$ for $\varepsilon$. If $m=0$ we are done. For fixed $m>0$ enlarge the domain to $0\le\eta_i\le m$, $4\eta_i\le p_i\le2/5$. First take endpoints in each $p_i$ by separate affinity. After these substitutions each monomial still contains at most one factor from each pair $(p_i,\eta_i)$, so we may take each $\eta_i$ equal to $0$ or $m$.

The last bracket is at least $-657/1000$ by its four corners. With at most two nonzero $\eta_i$ the bound divided by $m$ is at least $2-5m-2(657/1000)>43/1400$. Otherwise put $t=10m$ and let $l$ count the choices $p_i=4m$. The three columns give the coefficients of the lower bound divided by $m$ in the basis $(1-t)^2,2t(1-t),t^2$.
\begin{center}
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}crrr@{}}
\toprule
$l$ & Left & Middle & Right\\\midrule
0 & $43/1400$ & $32/175$ & $67/200$\\
1 & $271/1400$ & $97/700$ & $67/200$\\
2 & $9/40$ & $33/350$ & $67/200$\\
3 & $1/8$ & $1/20$ & $67/200$\\\bottomrule
\end{tabular}
\end{center}
For a quadratic $f$, the middle entry is $2f(1/2)-(f(0)+f(1))/2$. Thus $H\ge43m/1400$ throughout. This completes the proof of Theorem B.\hfill$\square$

\lead{Scope.} The proof allows different orbit sizes in all three parts. The complete pairs assumption enters both the prescribed small-triple capacity and the mixed densities. The calculation gives no density tolerance for missing edges between two remainders.

\newpage
\section{Exact computation and reproducibility}\label{checks}
\subsection{How to verify the inequalities}
Every computational proof above reduces a claim to the sign of explicitly specified polynomials on compact domains. For a box, first map each interval affinely to $[0,1]$. For a polynomial $P(X)=\sum_j a_j X^j$ of coordinate degrees $n=(n_i)$, the coefficient of index $k$ in its tensor Bernstein expansion is
\[
 b_k=\sum_{j\le k} a_j\prod_i\frac{\binom{k_i}{j_i}}{\binom{n_i}{j_i}} .
\]
Indeed multiply each monomial by $\prod_i(X_i+(1-X_i))^{n_i-j_i}$ and collect the products of $\binom{n_i}{k_i}X_i^{k_i}(1-X_i)^{n_i-k_i}$. These products are nonnegative and sum to one. Thus $b_k\ge0$ for every index suffices. The code uses rational arithmetic or integers with a positive common denominator. For homogeneous simplex coordinates the ordinary monomials themselves are nonnegative. Zero coefficients are allowed.

The following table separates finite sign checks from cellwise tests of particular examples. The first row counts the full-interval calculation only. An independent endpoint calculation and the earlier, weaker threshold check are also retained in the code.
\begin{center}\small
\begin{tabular}{@{}llrr@{}}
\toprule
Result & File & Positions & Zero\\\midrule
Z & \file{certificates.py} & 1,536 & 0\\
P & \file{positive_bounds.py} & 1,987 & 1\\
P$'$ & \file{relaxed.py} & 5,024 & 1\\
M & \file{blocks.py} & 3,216 & 2\\
M$_\theta$ & \file{theta_bounds.py} & 8,344 & 119\\
U & \file{unequal_bounds.py} & 869,878 & 24\\
A & \file{two_thirds.py} & 46,365 & 275\\
\midrule
\multicolumn{2}{@{}l}{Total} & 936,350 & 422\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Reproduction}
Extract the accompanying version 7 source archive. From that directory run
\begin{center}\file{python -B verify.py}\end{center}
with Python 3.9 or later, assertions enabled and no third-party libraries. The driver checks \file{SHA256SUMS.txt} before invoking the calculations. Compare the output with \file{expected.txt}. A digest checks agreement of files. It does not check the mathematical reduction.

\newpage
\lead{New checks in version 7.} For Theorem A the table counts 14,025 positions from the first two finite checks and 32,340 lower bounds from the third at $c=1/2$. The separate interval calculation uses 33,264 positions. The substitution $X_i=u_i/(1+u_i)$ followed by clearing $(1+u_i)^{n_i}$ gives the same Bernstein signs up to positive binomial factors. The supplementary program \file{orbit_examples.py} tests 3,826 two-label profiles and 540 profiles with unequal means, covering 37,088 cells. For Theorem B, \file{three_fifths.py} generates the four-row table and separately tests the certificate on 2,913 grid profiles and 500 random profiles drawn within the feasible density interval (seed 8943), covering 110,651 ordered cells. Zero-mass labels are retained on the grid. These examples play no role in the proof.

\lead{Tests on examples.} The script \file{rectangle.py} verifies the two-example construction at all four corners. The script \file{single_instance.py} tests the cyclic graph construction and all 27 ordered cells and 27 marginal lines. For M the grid contains 179 profiles, with 42,672 ordered cell checks across both endpoints. For the common-density extension, \file{theta_cases.py} independently recovers the coefficients from capacity and their prescribed difference. A grid of step $1/8$ gives 514 endpoint and branch tests covering 18,052 cells. For U the same script uses seed 60923 on 100 profiles and checks 6,874 cells across two endpoints. Together the two tests in \file{theta_cases.py} cover 24,926 cells. The expected failure by $3/80$ is checked explicitly.

The earlier array tests in \file{arrays.py}, \file{cross.py}, \file{positive_arrays.py} and \file{relaxed.py} compare the formulas with rational density data. These checks may detect an implementation error but do not prove an inequality on a continuous domain.

\section{Scope and remaining question}
The classes in the first table overlap. For example, use three orbits in each part, of sizes $16,4,4$, and the same matrix on every part pair:
\[
 \begin{pmatrix}5/8&1&1\\1&0&1/2\\1&1/2&1/2\end{pmatrix}.
\]
The partite degrees are $18,18,20$. The example satisfies X but neither Z nor the regularity conditions. It can be realized by cyclic differences $0,\ldots,9$ between large blocks and $0,1$ between half-dense small blocks. With sizes $9,2,1$ and matrix rows $(2/3,1,1),(1,0,0),(1,0,1)$, the degrees are $9,9,10$, illustrating Z without regularity. The two-orbit family at $p=1/4$ satisfies Z but fails X. The eight-cell example satisfies P and fails both X and the hypothesis of Z.

\lead{Remaining target.}
Does $q\ge3/5$ suffice without completeness between the remainders? Theorem A leaves the range $3/5\le q<2/3$ for this question. The scalar endpoints of Section~\ref{two} constrain one estimate. Neither those endpoints nor the obstruction to zero mass determines $\theta_{\rm cert}$ or $\theta^*$. The general partite degree problem and the asymptotic Daykin--H\"aggkvist conjecture remain outside these conclusions.

\newpage
\noindent\textbf{Acknowledgement.} The author thanks Hengzhi He for suggesting the extension beyond Cayley graphs. AI tools assisted with mathematical derivations, the verification programs and the preparation of this manuscript. The results have not undergone independent expert review or peer review.

\smallskip
\noindent\textbf{Licensing.} \textcopyright\ 2026 Xiangpeng Zhu. The paper and its text are licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. The verification software is distributed under the \href{https://github.com/Mgmiu/weighted-orbit-certificates/blob/main/LICENSE}{MIT License}.

\end{document}